\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=1.15in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{needspace}
\usepackage{xcolor}
\usepackage{tikz}
\definecolor{lowwave}{RGB}{21,80,129}
\definecolor{highwave}{RGB}{174,69,21}
\definecolor{gapbump}{RGB}{64,81,77}
\tikzset{
  phase axis/.style={draw=black!60, line width=.45pt},
  phase guide/.style={draw=black!34, densely dotted, line width=.45pt},
  pics/profile/.style={code={
    \draw[line width=.95pt,line join=round]
      (-1,0) -- plot[smooth] coordinates {
      (-0.9,-0.0002) (-0.85,-0.0248) (-0.8,-0.1977) (-0.75,-0.53)
      (-0.7,-0.8426) (-0.65,-0.9976) (-0.6,-0.973) (-0.55,-0.8122)
      (-0.5,-0.5728) (-0.45,-0.3026) (-0.4,-0.0345) (-0.35,0.2123)
      (-0.3,0.4278) (-0.25,0.6081) (-0.2,0.7527) (-0.15,0.8626)
      (-0.1,0.9395) (-0.05,0.985) (0,1) (0.05,0.985)
      (0.1,0.9395) (0.15,0.8626) (0.2,0.7527) (0.25,0.6081)
      (0.3,0.4278) (0.35,0.2123) (0.4,-0.0345) (0.45,-0.3026)
      (0.5,-0.5728) (0.55,-0.8122) (0.6,-0.973) (0.65,-0.9976)
      (0.7,-0.8426) (0.75,-0.53) (0.8,-0.1977) (0.85,-0.0248)
      (0.9,-0.0002)
      } -- (1,0);
  }},
  pics/subtraction/.style={code={
    \draw[draw=gapbump,fill=gapbump!35,line width=.7pt]
      (-1,0) -- plot[smooth] coordinates {
      (-0.9,0.0002) (-0.8,0.0286) (-0.7,0.1464) (-0.6,0.3247)
      (-0.5,0.5134) (-0.4,0.6832) (-0.3,0.8205) (-0.2,0.92)
      (-0.1,0.98) (0,1) (0.1,0.98) (0.2,0.92)
      (0.3,0.8205) (0.4,0.6832) (0.5,0.5134) (0.6,0.3247)
      (0.7,0.1464) (0.8,0.0286) (0.9,0.0002)
      } -- (1,0);
  }}
}

\newcommand{\frequencySupports}{%
\begin{tikzpicture}[x=.375cm,y=1cm,font=\small]
  \fill[lowwave!8] (12,.6) rectangle (20,1.8);
  \foreach \a in {6,22}
    \fill[highwave!10] (\a,-.6) rectangle ++(4,1.2);
  \foreach \a in {6,10,12,20,22,26}
    \draw[phase guide] (\a,-.6) -- (\a,1.8);
  \draw[phase axis] (12,1.86) -- (12,1.96) -- (20,1.96) -- (20,1.86);
  \node[fill=white,inner sep=2pt] at (16,1.96) {$J$};
  \node[left] at (12,1.96) {$3\pi/4$};
  \node[right] at (20,1.96) {$5\pi/4$};
  \foreach \h in {0,1.2}
    \draw[phase axis,->] (0,\h) -- (32.7,\h);
  \node[left] at (-.25,1.2) {$\textcolor{lowwave}{f(x)},\,\textcolor{gapbump}{c(x)}$};
  \node[left] at (-.25,0) {$\textcolor{highwave}{f(2x)},\,\textcolor{gapbump}{c(2x)}$};
  \pic[lowwave,xscale=1.9,yscale=.46] at (14,1.2) {profile};
  \pic[xscale=1.9,yscale=.46] at (18,1.2) {subtraction};
  \foreach \a in {7,23}{
    \pic[highwave,xscale=.95,yscale=.46] at (\a,0) {profile};
    \pic[xscale=.95,yscale=.46] at (\a+2,0) {subtraction};
  }
  \foreach \a/\lab in {0/0,8/{\pi/2},16/\pi,24/{3\pi/2},32/{2\pi}}{
    \draw[phase axis] (\a,.06) -- (\a,-.06);
    \node[below,text height=1.6ex] at (\a,-.6) {$\lab$};
  }
  \node[right] at (32.7,0) {$x$};
\end{tikzpicture}%
}

\newcommand{\windowEdge}{%
  plot[smooth] coordinates {
    (1,1) (1.1,1) (1.2,1) (1.3,0.99998)
    (1.4,0.99935) (1.5,0.9948) (1.6,0.97936) (1.7,0.94556)
    (1.8,0.8889) (1.9,0.8087) (2,0.70711) (2.1,0.58822)
    (2.2,0.4581) (2.3,0.32546) (2.4,0.20213) (2.5,0.10188)
    (2.6,0.03608) (2.7,0.00646) (2.8,0.00022) (2.9,0)
    (3,0)
  }%
}
\newcommand{\windowCurve}{%
  \draw (-1,1) -- (1,1);
  \draw \windowEdge;
  \draw[xscale=-1] \windowEdge;
}

\newcommand{\frequencyWindow}{%
\begin{tikzpicture}[x=1.02cm,y=1.85cm,font=\small]
  \fill[black!5] (1,0) rectangle (3,1);
  \foreach \a in {-3,-1,1,3,5,7}
    \draw[phase guide] (\a,0) -- (\a,1);
  \draw[phase guide] (-4,.7071) -- (2,.7071) -- (2,0);
  \draw[phase guide] (-4,1) -- (-1,1);
  \draw[phase axis,->] (-4,0) -- (8.25,0) node[right] {$y$};
  \draw[phase axis,->] (-4,0) -- (-4,1.22);
  \foreach \a/\lab in {0/0,.7071/{1/\sqrt{2}},1/1}
    \node[left] at (-4,\a) {$\lab$};
  \foreach \a/\lab in {-3/{-\tfrac34},-1/{-\tfrac14},0/0,1/{\tfrac14},
                       2/{\tfrac12},3/{\tfrac34},4/1,5/{\tfrac54},7/{\tfrac74}}{
    \draw[phase axis] (\a,0) -- ++(0,-.045);
    \node[below,text height=1.9ex] at (\a,-.045) {$\lab$};
  }
  \begin{scope}[lowwave,line width=1.2pt]
    \windowCurve
    \node[above] at (0,1) {$\psi(y)$};
  \end{scope}
  \begin{scope}[shift={(4,0)},highwave,line width=1.2pt,dashed]
    \windowCurve
    \node[above] at (0,1) {$\psi(y-1)$};
  \end{scope}
  \fill (2,.7071) circle[radius=1.35pt];
\end{tikzpicture}%
}

\newcommand{\weightCurve}{%
  (0,1) -- plot[smooth] coordinates {
      (1,1) (1.1,1) (1.2,1) (1.3,1)
      (1.4,0.9987) (1.5,0.9896) (1.6,0.9591) (1.7,0.8941)
      (1.8,0.7901) (1.9,0.654) (2,0.5) (2.1,0.346)
      (2.2,0.2099) (2.3,0.1059) (2.4,0.0409) (2.5,0.0104)
      (2.6,0.0013) (2.7,0) (2.8,0) (2.9,0)
      (3,0)
    } -- (4,0)%
}

\newcommand{\frequencySwitch}{%
\begin{tikzpicture}[font=\small]
  \begin{scope}[x=1.35cm,y=2.15cm]
    \fill[black!4] (1,0) rectangle (3,1);
    \foreach \a in {1,2,3} \draw[phase guide] (\a,0) -- (\a,1);
    \draw[phase guide] (0,.5) -- (4,.5);
    \draw[phase axis,->] (0,0) -- (4.22,0) node[right] {$y$};
    \draw[phase axis,->] (0,0) -- (0,1.17);
    \foreach \a/\lab in {0/0,1/{\tfrac14},2/{\tfrac12},3/{\tfrac34},4/1}{
      \draw[phase axis] (\a,0) -- ++(0,-.035);
      \node[below,text height=1.9ex] at (\a,-.035) {$\lab$};
    }
    \foreach \a/\lab in {.5/{\tfrac12},1/1}
      \node[left] at (0,\a) {$\lab$};
    \draw[lowwave,line width=1.2pt] \weightCurve;
    \begin{scope}[shift={(4,0)},xscale=-1]
      \draw[highwave,line width=1.2pt,dashed] \weightCurve;
    \end{scope}
    \node[lowwave,above] at (.7,1) {$p_n^2$};
    \node[highwave,above] at (3.3,1) {$p_{2n}^2$};
  \end{scope}
  \begin{scope}[shift={(8cm,0)},x=.19cm,y=1cm]
    \foreach \h/\lab in {2.35/0,1.2/{\tfrac12},.05/1}{
      \node[left] at (-.35,\h) {$y=\lab$};
      \draw[phase axis] (0,\h) -- (32,\h);
    }
    \pic[lowwave,xscale=1.9,yscale=.42] at (14,2.35) {profile};
    \pgfmathsetmacro{\halfheight}{.42/sqrt(2)}
    \pic[lowwave,xscale=1.9,yscale=\halfheight] at (14,1.2) {profile};
    \foreach \a in {7,23}{
      \pic[highwave,xscale=.95,yscale=\halfheight] at (\a,1.2) {profile};
      \pic[highwave,xscale=.95,yscale=.42] at (\a,.05) {profile};
    }
    \foreach \a/\lab in {0/0,16/{\pi/n},32/{2\pi/n}}{
      \draw[phase axis] (\a,.11) -- (\a,-.01);
      \node[below,text height=1.6ex] at (\a,-.06) {$\lab$};
    }
    \node[right] at (32,.05) {$x$};
  \end{scope}
\end{tikzpicture}%
}

\tikzset{
  proof arrow/.style={->,>=stealth,line width=.65pt,draw=black!82},
  retained band/.style={draw=lowwave,fill=lowwave!70,line width=.6pt},
  omitted band/.style={draw=highwave,fill=white,line width=.8pt}
}

\newcommand{\fourierGap}{%
\begin{tikzpicture}[x=2.24cm,y=1cm,font=\small]
  \foreach \m in {-2,...,2}
    \draw[phase guide] (\m,0) -- (\m,1.27);
  \foreach \h in {0,1.27}
    \draw[phase axis,->] (-2.62,\h) -- (2.65,\h) node[right] {$k$};
  \node[left,lowwave] at (-2.68,1.27) {$R\,e(x)$};
  \node[left,highwave] at (-2.68,0) {$v_n(t,x)$};
  \fill[lowwave] (0,1.27) circle[radius=2.6pt];
  \foreach \m in {-2,-1,1,2}{
    \draw[phase axis] (\m,1.21) -- (\m,1.33);
    \fill[highwave] (\m,0) circle[radius=2.35pt];
  }
  \draw[highwave,fill=white,line width=.9pt] (0,0) circle[radius=2.5pt];
  \foreach \m/\lab in {-2/{1-2n},-1/{1-n},0/1,1/{1+n},2/{1+2n}}
    \node[below,text height=1.6ex] at (\m,-.065) {$\lab$};
  \foreach \m in {-1,1}{
    \draw[<->,>=stealth,black!75,line width=.55pt,shorten <=1pt,shorten >=1pt]
      (0,.66) -- node[midway,fill=white,inner sep=2pt] {$n$} (\m,.66);
    \node[fill=white,inner sep=1pt,text=highwave] at (2.36*\m,0) {$\cdots$};
  }
\end{tikzpicture}%
}

\newcommand{\equalArcs}{%
\begin{tikzpicture}[font=\small]
  \fill[lowwave!11] (0,0) -- (135:1) arc (135:180:1) -- cycle;
  \fill[highwave!10] (0,0) -- (22.5:2) arc (22.5:45:2) -- cycle;
  \foreach \a in {135,180} \draw[lowwave!65] (0,0) -- (\a:1);
  \foreach \a in {22.5,45} \draw[highwave!65] (0,0) -- (\a:2);
  \foreach \rad/\step/\col in {1/45/lowwave,2/22.5/highwave}{
    \draw[\col!65,line width=.6pt] (0,0) circle[radius=\rad cm];
    \foreach \a in {0,\step,...,359}
      \draw[\col!80,line width=.55pt] (\a:{\rad-.06}) -- (\a:{\rad+.06});
  }
  \draw[lowwave,line width=2.2pt] (135:1) arc (135:180:1);
  \draw[highwave,line width=2.2pt] (22.5:2) arc (22.5:45:2);
  \draw[lowwave] (0,0) -- (225:1)
    node[pos=.55,below right,inner sep=1pt] {$n$};
  \draw[highwave] (0,0) -- (325:2)
    node[pos=.74,above right,inner sep=1pt] {$2n$};
  \fill (0,0) circle[radius=1.2pt];
  \begin{scope}[xshift=4cm]
    \node at (0,1.07) {Radius};
    \node at (3.4,1.07) {Angular period};
    \node at (6.8,1.07) {Arc length};
    \draw[black!35,line width=.45pt] (-.94,.72) -- (7.94,.72);
    \foreach \h/\col/\rad/\numerator in
      {.14/lowwave/n/{2\pi},-1/highwave/{2n}/{\pi}}{
      \node[\col,font=\normalsize] at (0,\h) {$\rad$};
      \node at (1.7,\h) {$\times$};
      \node[\col,font=\normalsize] at (3.4,\h) {$\displaystyle\frac{\numerator}{n}$};
      \node at (5.1,\h) {$=$};
      \node[\col,font=\normalsize] at (6.8,\h) {$2\pi$};
    }
  \end{scope}
\end{tikzpicture}%
}

\newcommand{\stateRecovery}{%
\begin{tikzpicture}[font=\small]
  \draw[lowwave,dashed,line width=.95pt] (0,0) circle[radius=1.8cm];
  \draw[highwave,line width=1.05pt]
    plot[domain=0:360,samples=121,smooth cycle,variable=\a]
      ({\a}:{1.8+.42*cos(4*(\a-38))});
  \coordinate (w) at (27:1.8);
  \coordinate (u) at (38:2.22);
  \draw[phase axis] (0,0) -- (1.24,0);
  \draw[phase axis] (.56,0) arc[start angle=0,end angle=27,radius=.56cm];
  \node at (13.5:.85) {$x$};
  \draw[lowwave,line width=.7pt] (0,0) -- (w)
    node[midway,above left,inner sep=1pt] {$R$};
  \fill (0,0) circle[radius=1.15pt] node[below left,inner sep=1.5pt] {$0$};
  \draw[proof arrow,shorten >=1pt] (w) -- (u) node[pos=.45,right,inner sep=8.5pt] {$v$};
  \fill[lowwave] (w) circle[radius=1.8pt];
  \node[lowwave] at (1.36,.47) {$w$};
  \fill[highwave] (u) circle[radius=1.8pt] node[above right,inner sep=3pt] {$u$};
  \begin{scope}[xshift=4.5cm,font=\normalsize]
    \node[highwave] (state) at (0,1.05) {$u(t,x)$};
    \node[lowwave] (polar) at (5.4,1.05) {$w=R(t)e(x)$};
    \node (value) at (2.7,-1.15) {$b(t,x)e(x)$};
    \draw[proof arrow] (state) -- node[above] {$\Phi^{-1}$} (polar);
    \draw[proof arrow] (state) -- node[below left] {$g$} (value);
    \draw[proof arrow] (polar) -- node[below right] {$B$} (value);
  \end{scope}
\end{tikzpicture}%
}

\newcommand{\tangentImage}{%
\begin{tikzpicture}[font=\small,>=stealth]
  \draw[black!45,line width=.65pt] (-2.4,0) ++(-18:2.4)
    arc[start angle=-18,end angle=43,radius=2.4cm];
  \draw[phase axis] (-2.4,0) -- (0,0) node[midway,below] {$R$};
  \fill (-2.4,0) circle[radius=1.1pt] node[below] {$0$};
  \draw[phase axis,->] (0,0) -- (1.12,0) node[right] {$e$};
  \draw[lowwave,->,line width=1.35pt] (0,0) -- (0,1.58)
    node[midway,right] {$e^\perp$};
  \fill[lowwave] (0,0) circle[radius=1.6pt] node[below right,inner sep=2pt] {$w$};
  \draw[proof arrow] (2,.62) -- node[above=2pt] {$D_wB(w)$} (4.15,.62);
  \begin{scope}[xshift=5cm]
    \draw[phase axis,->] (0,0) -- (0,1.48) node[left] {$e^\perp$};
    \draw[phase axis,->] (0,0) -- (3.8,0) node[right] {$e$};
    \draw[lowwave,densely dashed,line width=.8pt] (0,0) -- (3,0)
      node[midway,below=2pt] {$f'(nx)\,e$};
    \draw[lowwave,densely dashed,line width=.8pt] (3,0) -- (3,.54)
      node[above right,inner sep=2pt] {$\tfrac{f(nx)}{n}\,e^\perp$};
    \draw[highwave,->,line width=1.35pt] (0,0) -- (3,.54)
      node[pos=.47,above=4pt] {$D_wB(w)e^\perp$};
    \fill (0,0) circle[radius=1.25pt];
  \end{scope}
\end{tikzpicture}%
}

\newcommand{\sourceIntervals}{%
\begin{tikzpicture}[x=10.4cm,y=.415cm,font=\small]
  \foreach \a in {0,.2,.4,.8}
    \draw[phase guide] (\a,0) -- (\a,8.5);
  \draw[black!65,line width=.6pt] (1,0) -- (1,8.5);
  \draw[phase axis,->] (-.2,0) -- (1.07,0) node[right] {$t$};
  \foreach \a in {0,0.2,0.4,0.6,0.8,1}{
    \draw[phase axis] (\a,0) -- ++(0,-.17);
    \node[below] at (\a,-.17) {$\a$};
  }
  \node at (-.231,9) {$j$};
  \foreach \j in {2,...,9}{
    \pgfmathsetmacro{\startTime}{1-1/((\j-.75)*ln(2))}
    \pgfmathsetmacro{\endTime}{1-1/((\j+.75)*ln(2))}
    \node at (-.231,10-\j) {$\j$};
    \draw[black!12,line width=.4pt] (-.2,10-\j) -- (\startTime,10-\j);
    \ifnum\j<5
      \draw[retained band] (\startTime,10-\j-.23) rectangle (\endTime,10-\j+.23);
    \else
      \draw[omitted band] (\startTime,10-\j-.23) rectangle (\endTime,10-\j+.23);
    \fi
  }
  \draw[black!70,densely dashed] (.6,0) -- (.6,8.5) node[above] {$S$};
  \node[highwave] at (.873,.54) {$\cdots$};
  \fill[white] (.014,.86) rectangle (.405,3.98);
  \draw[retained band] (.04,3.04) rectangle (.088,3.50);
  \node[right] at (.098,3.27) {Retained ($j\le4$)};
  \draw[omitted band] (.04,1.51) rectangle (.088,1.97);
  \node[right] at (.098,1.74) {Omitted ($j>4$)};
\end{tikzpicture}%
}

\newcommand{\oscillatoryLimit}{%
\begin{tikzpicture}[font=\small]
  \foreach \freq/\offset/\countpts in {3/0/97,12/7.55/385}{
    \begin{scope}[xshift=\offset cm,x=5.86cm,y=.87cm]
      \node at (.5,1.36) {$n=\freq$};
      \foreach \h in {-2,-1,0,1}{
        \draw[phase guide] (0,\h) -- (1,\h);
        \node[left] at (0,\h) {$\h$};
      }
      \draw[phase axis] (0,-2) -- (0,1.12);
      \draw[phase axis,->] (0,0) -- (1.065,0) node[right] {$x$};
      \foreach \a/\lab in {0/0,.5/\pi,1/{2\pi}}{
        \draw[phase axis] (\a,-2) -- (\a,-2.085);
        \node[below,text height=1.6ex] at (\a,-2.085) {$\lab$};
      }
      \draw[highwave,line width=.72pt,line join=round]
        plot[domain=0:360,samples=\countpts,smooth,variable=\a]
          ({\a/360},{-1-.5*cos(\a)+(1-.5*cos(\a))*cos(2*\freq*\a)});
      \draw[lowwave,line width=1.35pt,preaction={draw=white,line width=2.3pt}]
        plot[domain=0:360,samples=65,smooth,variable=\a]
          ({\a/360},{-1-.5*cos(\a)});
    \end{scope}
  }
\end{tikzpicture}%
}

\newcommand{\modelApproximations}{%
\begin{tikzpicture}[font=\normalsize]
  \node[highwave] (can) at (0,0) {$M_{\kappa_M} Z_{\mathrm{can}}(\zeta_M)$};
  \node[lowwave] (trunc) at (6.2,0) {$Z^{N(M)}$};
  \node (limit) at (11.4,0) {$Z$};
  \draw[phase axis] (can) -- node[above=2pt,font=\small] {\Cref{lem:closure}}
    node[below=1pt] {$<\ve_M$} (trunc);
  \draw[phase axis] (trunc) -- node[above=2pt,font=\small] {\Cref{prop:model}}
    node[below=1pt] {$<\ve_M$} (limit);
  \draw[proof arrow,rounded corners=5pt]
    (can.south) -- (0,-1.34) -- node[midway,fill=white,inner xsep=7pt]
      {$<2\ve_M=1/(M+1)$} (11.4,-1.34) -- (limit.south);
\end{tikzpicture}%
}

\definecolor{link}{RGB}{15,75,116}
\usepackage[colorlinks=true,allcolors=link]{hyperref}
\hypersetup{
 pdftitle={Finite-time blow-up for vector-valued multiplicative heat equations},
 pdfauthor={Ilya Chevyrev},
 pdfsubject={A counterexample to global existence with a single scalar driver}}
\usepackage[capitalise,nameinlink,noabbrev]{cleveref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\T}{\mathbb T}
\newcommand{\R}{\mathbb R}

\newcommand{\cC}{\mathcal C}
\newcommand{\cD}{\mathcal D}
\newcommand{\s}{\mathfrak s}
\newcommand{\dd}{\mathrm d}
\newcommand{\ve}{\varepsilon}
\newcommand{\one}{\mathbf 1}
\newcommand{\I}{\mathcal I}
\newcommand{\X}{\mathsf X}
\newcommand{\Rec}{\mathcal R}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\av}[1]{\langle #1\rangle}
\newcommand{\cF}{\mathcal F}
\title{Finite-time blow-up for vector-valued\\multiplicative heat equations}
\author{Ilya Chevyrev\\[0.6em]
 \small Scuola Internazionale Superiore di Studi Avanzati (SISSA), Trieste}
\date{\today}

\begin{document}
\maketitle

\begin{abstract}
We construct a two-component solution of a non-linear
multiplicative heat equation (also called the generalised parabolic Anderson model, gPAM) on the circle that blows up in finite time. The forcing
coefficient is smooth and bounded with all derivatives bounded.
We use a single scalar driver $\xi$ belonging to
$L^\infty_t\cC_x^{-1-\ve}$ for every $\ve>0$.
We interpret the equation in the sense of regularity structures and the model that we construct above $\xi$ is defined globally and lies in the closure of renormalised canonical lifts of smooth drivers.
\end{abstract}

\section{Introduction}

Let $\T=\R/(2\pi\mathbb Z)$ and $L=\partial_t-\partial_x^2$. We study
the $\R^2$-valued non-linear multiplicative stochastic heat equation (also referred to as the generalised parabolic Anderson model, gPAM)
\begin{equation}\label{eq:formal-spde}
 Lu=g(u)\,\xi,\qquad u(0,\cdot)=u_0,\qquad u(t,x)\in\R^2.
\end{equation}
For scalar `noise', or forcing, $\xi\in\cC^{-\beta}_\s$ with $1<\beta<2$, the product
$g(u)\xi$ is singular in general and the equation is subcritical. We use regularity structures \cite{Hairer2014} to
define solutions locally in time.
We write $\cC^\lambda_\s$ for H\"older--Besov spaces with parabolic
scaling $\s=(2,1)$ and $\cC^\lambda(\T)$ for the spatial spaces.
Put $e(x)=(\cos x,\sin x)$.

\begin{theorem}\label{thm:main}
There exist a coefficient $g\in C_b^\infty(\R^2;\R^2)$, initial data
$u_0\in C^\infty(\T;\R^2)$, a scalar driver $\xi$ and a time
$0<T_*<\infty$ with the following properties.

The driver has compact support in time, is smooth on
$(-\infty,T_*)\times\T$ and vanishes for $t\ge T_*$. For every $\ve>0$,
\[
 \xi\in L^\infty\big(\R;\cC^{-1-\ve}(\T)\big)
 \subset\cC^{-1-\ve}_\s(\R\times\T).
\]
At the endpoint we have $\xi\notin\cC^{-1}_\s(\R\times\T)$.

For every $1<\beta<4/3$ and $\beta<\gamma<4-2\beta$, there is an
admissible model $Z=(\Pi,\Gamma)$ over $\xi$ on $\R\times\T$ with base noise homogeneity
$|\Xi|=-\beta$. It lies in the closure of renormalised canonical
models. More precisely, there are smooth scalar drivers
$\zeta_N\in C_c^\infty(\R\times\T)$ and constants $\kappa_N\in\R$,
independent of $\beta,\gamma$, such that
\[
 M_{\kappa_N}Z_{\mathrm{can}}(\zeta_N)\longrightarrow Z .
\]
Here $Z_{\mathrm{can}}$ is the canonical lift defined in
\eqref{eq:canonical}, and $M_\kappa$ subtracts $\kappa$ from the
realisation of $(\I\Xi)\Xi$.
Convergence holds in the model topology on every compact time interval,
for the solution sector below degree $\gamma$ and the forcing sector
below degree $\gamma-\beta$.

For this model and every initial-time weight $0<\eta<2-\beta$,
\eqref{eq:formal-spde} has a unique maximal solution on the level of modelled distributions
\[
 U\in\cD^{\gamma,\eta}([0,T_*)\times\T)
\]
in the sense of \cref{sec:lift}, with lifetime $T_*$. Its
reconstruction $u=\Rec U$ satisfies
\[
 u(t,x)=r(t)e(x)+O(1),\qquad
 r(t)=\exp\!\big(1/(T_*-t)\big),\qquad 0\le t<T_* .
\]
The error is uniform in $t,x$, and $u$ is independent of $\beta,\gamma,\eta$.
\end{theorem}

On $[0,T_*)$ we take the $\cD^{\gamma,\eta}$ bounds on each $[0,S]$
with $S<T_*$. The constants necessarily diverge as $S\uparrow T_*$.

\paragraph{Why the cutoff is $4/3$.}
Write $\alpha=2-\beta$ for the degree of the integrated noise $\I\Xi$.
To reconstruct the forcing at positive regularity we need
$\gamma>\beta$. If also $\gamma<2\alpha$, the expansion of $g(u)$
stops after the linear term. These two inequalities are compatible
precisely when $\beta<4/3$. In the range of \cref{thm:main} the
solution and forcing therefore use just three symbols each,
\[
 \one,\ \I\Xi,\ \X
 \qquad\text{and}\qquad
 \Xi,\ (\I\Xi)\Xi,\ \X\Xi ,
\]
where $\X$ denotes the spatial coordinate centred at the base point.
Only $(\I\Xi)\Xi$ requires an additional prescription.
\Cref{rem:full-range} explains how the construction extends to
$1<\beta<2$. For $0<\beta<1$ the product is covered by Young's
estimate \cite[Proposition~4.14]{Hairer2014}. We leave $\beta=1$ aside.

\paragraph{Scope.}
The example shows that global existence can fail in the closure of
renormalised canonical models. We impose the polynomial, re-expansion
and integration identities of
\cite[Definition~8.29]{Hairer2014} on the sectors above, as detailed
in \cref{sec:model}. For smooth data our choice of $(\I\Xi)\Xi$
gives the equation
\begin{equation}\label{eq:smooth}
 Lu=g(u)\xi-C\,Dg(u)g(u)
\end{equation}
with a deterministic function $C(t,x)$ specifying the lift of the
single driver. Along our solution $C\,g(u)=0$ before explosion.
For each smooth driver $\zeta_N$ in \cref{thm:main}, the reaction
$g(u)\zeta_N-\kappa_N Dg(u)g(u)$ is bounded and globally Lipschitz
in $u$, so the corresponding equation has a global solution.
Both the driver and the renormalisation constant vary with $N$.
We make no claim for time-independent spatial noise or the
BPHZ lift of a prescribed random noise \cite{BHZ2019,CH16}.
For space-time dependent renormalisation schemes see \cite{BB}.

\subsection{Related results}

The local theory of gPAM was first developed using regularity structures
\cite{Hairer2014} and paracontrolled distributions \cite{GIP15}. On a
compact domain the linear equation can be iterated globally by linearity.
For scalar nonlinear gPAM, Cannizzaro, Friz and Gassiat
\cite[Proposition~3.28]{CFG17} observed that if the coefficient vanishes
at $\pm M$ with $M\ge\|u_0\|_\infty$, these constants provide barriers
for the regularised equations. For deterministic spatial forcing, Chouk
and Friz \cite[Proposition~5.1 of the arXiv version]{CF} proved global
existence for mean-zero $h\in L^2(\T^2)$, and Friz and Klose
\cite[Proposition~B.1]{FK} treated general $h\in L^2(\T^2)$.
A dissipative drift can also prevent blow-up, as shown in
\cite{ChevyrevGubinelli, EsquivelWeber, Zhang} with a polynomial reaction term.

For scalar coefficients in $C_b^2(\R)$, Chandra, de Lima Feltes and Weber
\cite[Theorems~1 and~2, Remarks~2 and~3]{CFW} obtained a priori bounds in
finite volume for enhanced space-time noise of parabolic regularity
$-1-\kappa$, with $0<\kappa<\kappa_*$ and $\kappa_*\simeq0.132$.
Their estimates allow several drivers. A key step is to write a leading
error term as a transport term, to which the maximum principle applies.
Shen, Zhu and Zhu \cite[Theorem~1.2]{SZZ} combined this idea with
paracontrolled calculus and frequency localisation on $\T^2$.
For their enhanced noise, with first level in
$L^\infty_t\cC_x^{-1-\kappa}$, they obtained global well-posedness for
$0<\kappa<(7-\sqrt{33})/8$. On $\R^2$ they proved global existence in
polynomially weighted spaces for $0<\kappa<\sqrt5-2$, and uniqueness
under an additional Lipschitz condition on the second derivative of the
coefficient \cite[Theorem~2.2]{SZZplane}.

An important scalar example with two drivers is the dynamical sine-Gordon
model. After subtracting the stochastic convolution, the addition formula
for the sine produces two bounded coefficients multiplying renormalised
random distributions. For the local theory see
\cite{HS16,CHS}. Chandra, de Lima Feltes and Weber \cite{CFW} applied
their bounds to this equation. Bringmann and Cao
\cite[Theorem~1.1]{BC} proved almost sure global well-posedness for the
massive dynamics on $\T^2$ for coupling $\theta^2<6\pi$, using a deterministic
resonant equation and probabilistic estimates specific to the model.

Recent work on long-time behaviour also uses scalar a priori bounds. The work~\cite{GV} studies invariant manifolds and stability for
singular SPDEs. Moreover \cite{BNGV} obtains
random attractors for damped gPAM with temporally fractional Gaussian
noise and for the massive sine-Gordon equation. In a different direction, \cite{ZY} proves a continuation criterion in $L^\infty$ for
gPAM with spatial white noise on $\T^2$ and a Caputo time derivative of
order in $(0,1]$. Such a criterion leaves open whether explosion occurs.

The result closest to ours is the scalar estimate of \cite[Theorem~1.1]{ES}. They treat finitely many drivers in
the full subcritical range $0<\beta<2$ on the torus, for smooth
approximations renormalised by strong preparation maps. Their argument
explains the relevance of the target dimension. In the massless case,
start the equation at a constant $a$ and subtract $a$ from its solution.
The translated coefficients have the same bounds, so the time for which
the solution stays close to $a$ can be chosen independently of $a$.
Scalar comparison with the two solutions started at
$\pm\|u_0\|_\infty$ then covers general bounded initial data.
This strategy is adapted in \cite{SS} to the scalar generalised
KPZ equation for symmetric models.

To compare the argument in \cite{ES} to our setting, their translation argument still works for vector-valued solutions,
but the comparison step
has no such general extension.
In our example, the leading profile $w(t,x)=r(t)e(x)$ traces a circle
of radius $r(t)$ as $x$ runs around $\T$. At each fixed time only its
direction varies in space, yet $|\partial_x w(t,x)|=|w(t,x)|=r(t)$
tends to infinity as $t\uparrow T_*$. A smooth scalar function of
constant magnitude on $\T$ must be constant.

\subsection{Rough idea of the construction}

We use the radius and angle of the state to encode a rapidly oscillating function
$b(t,x)$. Its spatial mean is zero, while its mean square is one.
Put $A=r'+r$. The driver is $\xi=A b$ and we arrange that
$g(u)=b e$. The forcing then becomes
\[
       g(u)\xi=A b^2 e=A e+A(b^2-1)e .
\]
The first term produces exactly $r e$. The second oscillates at
frequencies of order $r$, so the heat equation reduces its size by a
factor of order $r^{-2}$. The resulting correction is small enough
that we can still recover time and angle from the state and define
$g$ as a function of $u$ alone (\cref{fig:state}).

The same oscillations leave gaps where $b=0$. We put the subtraction
$C$ in these gaps. It cancels the large spatial mean in the second
level of the model without affecting the solution. This is the reason
for using waves supported on only part of each period.

To realise this variable subtraction using only constants, we add a
much faster oscillation to each smooth truncation of the driver.
It tends to zero at the noise level, while its product with its heat
potential contributes $\kappa-C$ at the second level. Subtracting
$\kappa$ then leaves exactly the desired correction $-C$.

\Cref{sec:construction} constructs the coefficient, the data and the
exploding trajectory. \Cref{sec:bounds} proves spatial estimates
uniform in time and deduces the parabolic model bounds.
\Cref{sec:solution} constructs the model and identifies the solution.

\paragraph{AI Use Statement.}
The results of this manuscript were discovered via chat with ChatGPT Astra 6 Pro on 12 September 2026.
The initial construction proposed by AI involved $\R^2$-valued solution and 4 driving noises.
The current solution arose from a series of improvements, including with help of Astra 6.3, and now applies with a scalar noise.
Formalisation was conducted by Astra 6.3 via Codex.
I.C. has understood, reviewed, and edited the draft to improve the presentation.

\paragraph{Formalisation.}
The main results of this manuscript have been formalised in Lean~4.
This includes the intermediate results in every numbered lemma and proposition, as well as \cref{rem:time-regularity,rem:threshold}.
The proof of \cref{thm:main} uses the explicit six-symbol formulation of \cref{sec:solution}.
The extension to the full singular range in \cref{rem:full-range} is partially formalised.
The Lean source and instructions for checking the proofs are available at
\url{https://github.com/ichevyrev/gPAM_blow_up}.

\paragraph{Acknowledgements.}
I.C. acknowledges support from the European Research Council (ERC) via the Starting Grant SQGT 101116964.

\section{The construction}\label{sec:construction}

\subsection{Two neighbouring frequencies}

Write $\av{f}=(2\pi)^{-1}\int_\T f(x)\,\dd x$.
Take $J=(3\pi/4,5\pi/4)$, so that $J\cap 2J$ is empty modulo $2\pi$.
Choose a nonzero smooth bump $F\colon\T\to\R$ supported in the left half of $J$,
set $f=-F''$ and rescale $F$ so that $\av{f^2}=1$. Choose a smooth
nonnegative bump $c$ in the right half of $J$ with
\begin{equation}\label{eq:bump}
 \av c=\av{Ff}=\av{(F')^2}.
\end{equation}
Thus $\av f=0$, and $Ff-c$ also has mean zero.

We use the dyadic spatial frequencies $n=2^j$ with $j\ge2$.
All sums below are over these $n$.
The wave $f(nx)$ consists of $n$ copies of $f$ around $\T$.
By our choice of $J$, the points $x$ and $2x$ cannot both lie in $J$
(\cref{fig:frequency-supports}). Replacing $x$ by $nx$ shows that
$f(nx)$ and $f(2nx)$ have disjoint supports.

\begin{figure}[!ht]
 \centering
 \frequencySupports
 \caption{The upper band marks $J$ and the two lower bands mark its
 preimage under doubling. The grey bumps lie in gaps of both waves,
 which gives $Cb=0$ in \eqref{eq:data}. The heights of $f$ and $c$
 are scaled separately.}
 \label{fig:frequency-supports}
\end{figure}

For the construction we place the explosion at time $1$. For $t<1$ put
\begin{equation}\label{eq:A}
    s=\frac1{1-t},\qquad R(t)=e^s,\qquad
 A=R'+R=R(1+s^2).
\end{equation}
In the proof of \cref{thm:main} we take initial data at a later time
$t_0\in(0,1)$. The radius in the theorem is then $r(t)=R(t_0+t)$
and the lifetime is $T_*=1-t_0$.

To switch smoothly between frequencies, choose a smooth angle
$\theta$ increasing from $0$ to
$\pi/2$ on $[-3/4,-1/4]$ and constant outside. Set
\[
 \psi(y)=\sin\theta(y)\cos\theta(y-1).
\]
Then $\psi$ vanishes outside $[-3/4,3/4]$ and equals one on
$[-1/4,1/4]$. For $0\le y\le1$ the only integer translates that can
be nonzero are $\psi(y)=\cos\theta(y-1)$ and
$\psi(y-1)=\sin\theta(y-1)$, as shown in \cref{fig:psi}.
Their squares sum to one.

\begin{figure}[!ht]
 \centering
 \frequencyWindow
 \caption{A symmetric choice of $\psi$ and its translate. The shaded
 interval marks the transition between the two weights. At $y=1/2$
 both equal $1/\sqrt{2}$.}
 \label{fig:psi}
\end{figure}

For each dyadic frequency $n=2^j$ with $j\ge2$, set
\[
 p_n(t)=\psi(\log_2 R(t)-j),\qquad
 b(t,x)=\sum_{n\geq4} p_n(t) f(nx).
\]
Each active frequency satisfies $R/2<n<2R$. For $n\le R\le2n$ only
$p_n=\psi(y)$ and $p_{2n}=\psi(y-1)$ can be nonzero, where
$y=\log_2(R/n)$. Thus for $R\ge4$,
\begin{equation}\label{eq:partition}
 \sum_{n\geq4} p_n^2=1,\qquad
 b^2=\sum_{n\geq4} p_n^2 f(nx)^2,\qquad \av b=0,\quad\av{b^2}=1 .
\end{equation}
Here and below spatial averages are at fixed time. The weights overlap
in time while the waves remain disjoint in space (\cref{fig:frequency-switch}).

\begin{figure}[!ht]
 \centering
 \frequencySwitch
 \caption{Squared weights (left) and profiles of $b$ on $[0,2\pi/n]$ (right)
 for the switch in \cref{fig:psi}, with $y=\log_2(R/n)$.
 At $y=1/2$ each wave contributes $1/2$ to $\av{b^2}$.}
 \label{fig:frequency-switch}
\end{figure}

Recalling $c$ from above \eqref{eq:bump} and $A$ from \eqref{eq:A}, define the scalar driver, its spatial potential and the subtraction by
\begin{equation}\label{eq:data}
 \xi=A b,\qquad
 W=A\sum_{n\geq4}\frac{p_n}{n^2}F(nx),\qquad
 C=A^2\sum_{n\geq4}\frac{p_n^2}{n^2}c(nx).
\end{equation}
Then $\xi=-\partial_x^2W$ and $C b=0$.
Since \(F(nx)\) and \(f(mx)\) have disjoint spatial supports whenever \(n\ne m\) are simultaneously active, all cross terms in \(W\xi\) vanish. Thus
\begin{equation}\label{eq:Z}
 E:=W\xi-C=A^2\sum_{n\geq4}\frac{p_n^2}{n^2}(Ff-c)(nx).
\end{equation}
The formula on the right will define $E$ as a distribution across $t=1$.
There will be no need to define $W\xi$ or $C$ separately there.

\subsection{Solving a linear heat equation}

Identify $\R^2$ with $\mathbb C$, so $e(x)=e^{ix}$. All derivatives
with respect to the state are real derivatives. Let $d_m$ be the
Fourier coefficients of $f^2-1$. Then $d_0=0$ and
$\sum_m |m|^k|d_m|<\infty$ for every $k\ge0$. Multiplication by $e(x)$
shifts each frequency by one, so
\[
 (f(nx)^2-1)e(x)=\sum_{m\ne0}d_m e^{i k_{mn}x},
 \qquad k_{mn}=mn+1.
\]
For each spatial frequency $k\in\mathbb Z$, define the operator $H_k$
on $C_c^\infty(\R)$ by
\[
 (H_k a)(t):=\int_0^\infty a(t-h)e^{-k^2h}\,\dd h .
\]
Differentiating under the integral and then integrating by parts in $h$ gives
\[
 \partial_t(H_k a)(t)
 =\int_0^\infty a'(t-h)e^{-k^2h}\,\dd h
 =a(t)-k^2(H_k a)(t).
\]
Thus $H_k a$ solves the Fourier mode equation $(\partial_t+k^2)H_k a=a$.
It is causal since its value at $t$ depends only on $a$ up to time $t$.

Define $a_n(t)=A(t)p_n(t)^2$ for $t<1$ and $a_n(t)=0$ for $t\ge1$. Set
\begin{equation}\label{eq:v}
 v_n(t,x)=\sum_{m\ne0}d_m e^{i k_{mn}x}H_{k_{mn}}a_n(t),
 \qquad v=\sum_n v_n,\qquad u=R\,e+v .
\end{equation}
Since $d_0=0$, the leading frequency $1$ is absent from $v_n$
(\cref{fig:fourier-gap}). Each remaining mode has $|k_{mn}|\ge n-1$,
so the heat response gains a factor of order $n^{-2}$.

\begin{figure}[!ht]
 \centering
 \fourierGap
 \caption{Spatial frequencies for a fixed $n$. The open circle marks
 the missing mode $k=1$ in the correction. The nearest possible
 frequencies of $v_n$ are $1-n$ and $1+n$.}
 \label{fig:fourier-gap}
\end{figure}

Only finitely many $n$ contribute up to any time $t<1$.
Thus $Lv_n=a_n(f(nx)^2-1)e$, with termwise differentiation justified
below. Since $L(R\,e)=A e$, \eqref{eq:partition} yields
\begin{equation}\label{eq:linear}
 Lu=A b^2 e\qquad (R\ge4).
\end{equation}

\begin{lemma}\label{lem:correction}
The correction $v$ is smooth for $t<1$ and uniformly bounded there.
For $R>4$ its joint derivatives in $(t,x)$ satisfy
\[
 \|D_{t,x}^m v(t,\cdot)\|_\infty
 \lesssim_m R^{m-1}(\log R)^{2m+3},\qquad m\ge1 .
\]
\end{lemma}

\begin{proof}
On the support of $p_n$, $|s-\log n|\le\log 2$. As $n\ge4$, this
gives $s\asymp\log n$. Each time derivative therefore costs at most
two powers of $\log n$ since $\partial_t=s^2\partial_s$.
Thus for $a=A p_n$ or $A p_n^2$ we have
$\|\partial_t^q a\|_\infty\lesssim_q n(\log n)^{2q+2}$.
For $k\ne0$, $\partial_t H_k a=H_k a'$ and
$\|H_k a\|_\infty\le |k|^{-2}\|a\|_\infty$.
Using $n/2\le |k_{mn}|\le 2|m|n$ for $m\ne0$ gives absolute,
uniform convergence after any number of differentiations and
\[
 \|\partial_t^q\partial_x^b v_n\|_\infty
 \lesssim_{q,b} n^{b-1}(\log n)^{2q+2}.
\]
The bound at $q=b=0$ is summable over all dyadic $n$.
At order $m=q+b\ge1$ we can use $n^{m-1}(\log n)^{2m+2}$ for every
derivative. By monotonicity of $R$, only $n\le2R(t)$ can have been
active by time $t$. There are $O(\log R)$ such dyadic frequencies.
\end{proof}

\subsection{A coefficient depending only on the state}

For $w=R\,e(x)$, $R>4$, write $t(R)=1-1/\log R$ and set
\[
 V(w)=v(t(R),x),\qquad B(w)=b(t(R),x)e(x).
\]
Periodicity makes these definitions single-valued. In a neighbourhood
of $w$, use the branch of $\log(z/w)$ vanishing at $z=w$. Its real and
imaginary parts give the increments of $\log R$ and $x$. Their
derivatives of order $k\ge1$ at $w$ are $O_k(R^{-k})$ by scaling.
The same bound holds for $t(R)$ since all positive derivatives of
$s\mapsto 1-1/s$ are bounded for $s>\log 4$.

One period of $f(nx)$ spans an angle $2\pi/n$ and hence an arc of
length $2\pi R/n$ on the circle of radius $R$ (\cref{fig:arc-length}).
This length is bounded above and away from zero uniformly in \(t\) and \(n\), since \(R/2<n<2R\) whenever the wave is active.

\begin{figure}[!ht]
 \centering
 \equalArcs
 \caption{At $R=n$ and $R=2n$ the active waves are $f(nx)$ and
 $f(2nx)$, respectively. Each highlighted arc spans one period
 and has length $2\pi$. The drawing uses $n=8$.}
 \label{fig:arc-length}
\end{figure}

We claim that all derivatives of \(B\) with respect to \(w\) are uniformly bounded on \(\{|w|>4\}\). Indeed, at most two waves contribute locally. On the support of each weight we have \(n\asymp R\), so \(\|D_w^k(nx)\|\lesssim_k nR^{-k}\) for \(k\ge1\). Since \(f\) has bounded derivatives of every order, the chain rule gives
\(
\|D_w^k f(nx)\|\lesssim_k (n/R)^k\lesssim_k 1.
\)
Similarly, the \(k\)-th derivatives of \(\psi(\log_2 R-j)\) and \(e(x)\) are \(O_k(R^{-k})\). The claim now follows from the product rule.

For $V$, the chain
rule and \cref{lem:correction} give, for $m\ge1$,
\[
 |D_w^m V(w)|\lesssim_m
 R^{-m}\!\sum_{i=1}^m |(D_{t,x}^i v)(t(R),x)|
 \lesssim_m R^{-1}(\log R)^{2m+3}.
\]
Thus $V$ is bounded and $D_w V$ tends to zero at infinity.

Let $\chi_{R_0}$ be a smooth radial cutoff equal to zero on $|w|\le R_0$
and one on $|w|\ge2R_0$, obtained by dilation of a fixed cutoff.
Extend the cutoff products by zero. For $R_0$ large,
$\|D_w(\chi_{R_0} V)\|_\infty<1/2$, so
\[
 \Phi(w)=w+\chi_{R_0}(w)V(w),\qquad
 g=(\chi_{R_0} B)\circ\Phi^{-1}
\]
define a global diffeomorphism $\Phi\colon \R^2\to\R^2$ and a coefficient
$g\in C_b^\infty(\R^2;\R^2)$ respectively. Indeed $w=y-\chi_{R_0}(w)V(w)$ is a contraction
for every $y$, and differentiating the inverse identity successively
bounds every positive-order derivative of $\Phi^{-1}$.

For $R(t)\ge2R_0$ we have $u=\Phi(R\,e)$. Applying $\Phi^{-1}$ to $u$
recovers $w=R\,e(x)$, hence both $t=t(R)$ and $x\in\T$
(\cref{fig:state}). Thus $g(u)=B(w)=b e$ and
\begin{equation}\label{eq:conclusion}
 Lu=g(u)\xi,\qquad C\,g(u)=0 .
\end{equation}
This proves \eqref{eq:smooth} along $u$. Its length tends to infinity
uniformly in space since $v$ stays bounded.

\begin{figure}[!ht]
 \centering
 \stateRecovery
 \caption{At fixed $t$ with $R(t)\ge2R_0$, $\Phi$ maps the dashed circle
 to the curve $x\mapsto u(t,x)$. The deformation is schematic.
 The angle $x$ is read from $\Phi^{-1}(u)$.}
 \label{fig:state}
\end{figure}

\begin{remark}[Relation to the transport term]\label{rem:transport}
In the scalar maximum principle argument of \cite{CFW}, the transport
term vanishes at a spatial extremum. At a spatial maximum of $|u|^2$
we only have $u\cdot\partial_xu=0$. For $R\ge 2R_0$, $\xi=-\partial_x^2W$ gives
\[
 Lu=-\partial_x\big(g(u)\partial_xW\big)
       +(\partial_xW)\,Dg(u)\partial_xu .
\]
In the second term, $Dg(u)$ can give a tangential derivative a radial
component (\cref{fig:tangent}). For $w=R\,e(x)$ and $e^\perp=\partial_x e$,
\[
 Dg(u)\partial_xu=R\,D_wB(w)e^\perp=(\partial_x b)e+b\,e^\perp .
\]
Projecting the transport term onto $e$ and averaging gives
$\av{\partial_xW\,\partial_x b}=\av{\xi b}=A=R'+R$.

\end{remark}

\begin{figure}[!ht]
 \centering
 \tangentImage
 \caption{At $R=n$ we have $b=f(nx)$. The image of the unit tangent
 under $D_wB(w)$ has tangential component $O(n^{-1})$, while its
 radial component $f'(nx)$ can be of order one.}
 \label{fig:tangent}
\end{figure}

\section{Bounds through the explosion time}\label{sec:bounds}

Truncate the sums in \eqref{eq:data} and \eqref{eq:Z} over $n=2^j$ at $j\le N$
and denote the results by $\xi^N,W^N,C^N,E^N$.
Each summand is smooth and compactly supported in \((-\infty,1)\times\mathbb T\). We extend it to \(\mathbb R\times\mathbb T\) by setting it equal to zero for \(t\ge1\).
For $j\geq 2$, since $\psi$ vanishes outside $[-3/4,3/4]$, the weight $p_{2^j}(t)$
can be nonzero only if $|s/\log 2-j|\le 3/4$, where $s=1/(1-t)$,
that is, if
\[
 t\in I_j:=\left[1-\frac{1}{(j-3/4)\log 2},\,
                  1-\frac{1}{(j+3/4)\log 2}\right].
\]
All $I_j$ lie in $I=[1-1/\log 2,1]$, so $I$ contains the time supports
of all four fields. Both endpoints of $I_j$ tend to $1$ as $j\to\infty$.
The intervals have length of order $j^{-2}$, while their distance
from $1$ is of order $j^{-1}$ (\cref{fig:time-bands}).

\begin{figure}[!ht]
 \centering
 \sourceIntervals
 \caption{The intervals $I_j$ for $2\le j\le9$ before the time shift.
 Only adjacent rows overlap. For $N=4$, every omitted interval starts
 after $S=0.6$.}
 \label{fig:time-bands}
\end{figure}

We first work at a fixed time. On the spatial cover of $\T$, put
\[
 \phi_y^\lambda(x)=\lambda^{-1}\phi\big((x-y)/\lambda\big),
 \qquad 0<\lambda\le1,
\]
where $\phi\in C^2(\R)$ is supported in $[-1,1]$ and has $C^2$ norm
at most one. For $-2<\sigma<0$ we use the spatial test norm
\[
 \|h\|_{\cC^\sigma(\T)}
 =\sup_{y,\lambda,\phi}\lambda^{-\sigma}
      |\langle h,\phi_y^\lambda\rangle|.
\]
The pairings extend to $C^2$ tests by density, using a finite
partition of unity and the bound at scale one. For $0<\sigma<1$
we use the H\"older norm with distance $|x-y|$ in space and
$d((t,x),(s,y))=|t-s|^{1/2}+|x-y|$ in space-time.

For $z=(s,y)$ put
\[
 \varphi_z^\lambda(t,x)=\lambda^{-3}
 \varphi\big((t-s)/\lambda^2,(x-y)/\lambda\big),
\]
where $\varphi$ has $C^2$ norm at most one and is supported in the
unit parabolic ball.

\begin{lemma}[Time slicing]\label{lem:slicing}
Let $-2<\sigma<0$ and $h\in L^\infty_t\cC_x^\sigma$.
Writing $\phi_r=\varphi(r,\cdot)$, we have
\[
 \langle h,\varphi_z^\lambda\rangle
 =\int_{-1}^1\langle h(s+\lambda^2 r,\cdot),(\phi_r)_y^\lambda\rangle\,\dd r .
\]
In particular, $L^\infty_t\cC_x^\sigma\hookrightarrow\cC^\sigma_\s$.
If also $Q\in\cC^\alpha_\s$ with $0<\alpha<1$, then
\[
 \big|\langle (Q(\cdot,y)-Q(s,y))h,\varphi_z^\lambda\rangle\big|
 \lesssim \lambda^{\alpha+\sigma}
 \|Q\|_{\cC^\alpha_\s}\|h\|_{L^\infty_t\cC_x^\sigma}.
\]
For test centres in a time strip it suffices to take the norms on
the strip enlarged by one unit on each side.
\end{lemma}

\begin{proof}
The identity follows by setting $t=s+\lambda^2 r$.
Each $\phi_r$ is an admissible spatial test, so the integrand is
bounded by $\lambda^\sigma\|h\|_{L^\infty_t\cC_x^\sigma}$ almost
everywhere. This proves the embedding. For the second estimate the
extra factor $Q(s+\lambda^2 r,y)-Q(s,y)$ is bounded by
$\lambda^\alpha\|Q\|_{\cC^\alpha_\s}$.
\end{proof}

Let $P$ be the causal heat kernel on the circle. Fix a splitting
$P=K+\widehat K$ on $\R\times\T$ and write
\[
 \widetilde Q^N=P*\xi^N,\qquad
 Q^N=K*\xi^N=\widetilde Q^N-\widehat K*\xi^N .
\]
For the usual localised integration map, take $K$ to be the spatial
periodisation of the compactly supported causal singular kernel with
moment cancellations through degree three constructed in
\cite[Lemma~5.5 and proof of Lemma~7.7]{Hairer2014}. Keep the entire
smooth remainder $\widehat K=P-K$. All its derivatives are bounded
on $\R\times\T$. Indeed, for large positive times it equals $P$,
whose Fourier coefficients are $(2\pi)^{-1}e^{-k^2t}$ for $k\in\mathbb Z$,
and it vanishes for negative times. The estimates also apply to the
full heat potential, with $\widehat K=0$.

\Needspace{12\baselineskip}
\begin{proposition}\label{prop:bounds}
Let $1<\beta<4/3$ and $\alpha=2-\beta$. Then
\[
 \xi^N\to\xi\ \text{in }L^\infty_t\cC_x^{-\beta},\qquad
 E^N\to E\ \text{in }L^\infty_t\cC_x^{\alpha-\beta},\qquad
 Q^N\to Q\ \text{in }\cC^\alpha_\s.
\]
The centred second level
\[
 B_y^N(t,x)=\big(Q^N(t,x)-Q^N(t,y)\big)\xi^N(t,x)-C^N(t,x)
\]
satisfies
\begin{equation}\label{eq:slice}
 |\langle B_y^N(t,\cdot),\phi_y^\lambda\rangle|
 \lesssim_\beta \lambda^{\alpha-\beta}
\end{equation}
uniformly in $N,t,y,\lambda,\phi$.
The bound \eqref{eq:slice} also holds with \(B_y^N\) replaced by \(B_y^N-B_y^M\), with an implicit constant tending to zero as \(N,M\to\infty\).
\end{proposition}

For $\beta=1+\ve$ we thus have convergence of $Q^N$ in
$L^\infty_t\cC_x^{1-\ve}$ and of $E^N$ in $L^\infty_t\cC_x^{-2\ve}$.
In \eqref{eq:slice} the test is
centred at the point $y$ where we subtract the value of $Q^N$.

\begin{proof}
\emph{The driver and the mean-zero product.}
For any smooth mean-zero function $h$ on $\T$ and $0<\theta<2$,
\[
 |\langle h(n\,\cdot),\phi_y^\lambda\rangle|
 \lesssim_h \min\{1,(n\lambda)^{-2}\}\le(n\lambda)^{-\theta}.
\]
Indeed, write $h=H''$ with $H$ periodic and integrate by parts twice
for $n\lambda\ge1$. Thus $\|h(n\,\cdot)\|_{\cC^{-\theta}}\lesssim_h n^{-\theta}$.
Apply this to $f$ and $Ff-c$, both of mean zero by \eqref{eq:bump}.
Since $|Ap_n|\lesssim n\log^2 n$, the $n$th terms
of $\xi^N$ and $E^N$ in \eqref{eq:data} and \eqref{eq:Z} are bounded
in the stated norms by constants times $n^{1-\beta}\log^2 n$ and
$n^{\alpha-\beta}\log^4 n$, respectively. Both bounds are summable over
dyadic $n$. Thus $\xi^N\to\xi$ in $L^\infty_t\cC_x^{-\beta}$ and
$E^N\to E$ in $L^\infty_t\cC_x^{\alpha-\beta}$.

\emph{The potential.}
By \cref{lem:slicing}, $\xi^N\to\xi$ in $\cC^{\alpha-2}_\s$ since
$\alpha-2=-\beta$. The classical parabolic Schauder estimate for the
localised kernel gives $Q^N\to Q=K*\xi$ in $\cC^\alpha_\s$.

\emph{The centred product.} Introduce the smoother difference
\[
 Y^N:=Q^N-W^N=-K*\partial_tW^N-(L\widehat K)*W^N ,
\]
where we used $\xi^N=LW^N-\partial_tW^N$ and $LK=\delta_0-L\widehat K$.
Both $W^N$ and $\partial_tW^N$ converge in $\cC^\alpha_\s$.
Indeed, $\|F(n\,\cdot)\|_{\cC^\alpha}\lesssim n^\alpha$ and the time
derivative bounds in the proof of \cref{lem:correction} give the
summable bound $O(n^{\alpha-1}\log^6 n)$ for their $n$th terms.
Since $W^N$ is supported in $I\times\T$ and $\widehat K$ has bounded
derivatives of all orders, both $(L\widehat K)*W^N$ and
$\widetilde Q^N-Q^N=-(\partial_x^2\widehat K)*W^N$ converge uniformly
with all derivatives. Applying Schauder's estimate to $K*\partial_tW^N$
thus gives convergence of $Y^N$ in $\cC^{2+\alpha}_\s$, hence uniformly
in $C^2(\T)$, for either choice of kernel.

At a fixed time, suppressing $t$ and $N$, we have
\begin{equation}\label{eq:split}
 B_y=E-W(y)\xi+\big(Y-Y(y)\big)\xi .
\end{equation}
In the term $W(y)\xi$, only the frequencies $n/2,n,2n$ of $W$
can accompany the $n$th wave of $\xi$ (\cref{fig:time-bands}).
Their combined size is $O(n^{-1}\log^2 n)$ and they are independent
of $x$. Applying the mean-zero estimate to $f$ with
$\theta=\beta-\alpha$ gives the same bound as for the $n$th term of $E$.
Each contribution is fixed once $2^N\ge2n$.

Finally, the rescaled test
$r\mapsto (Y(y+\lambda r)-Y(y))\phi(r)$ has $C^2$ norm
$O(\lambda\|Y\|_{C^2})$. The last term of \eqref{eq:split} therefore
costs $O(\lambda^{1-\beta})$, which suffices since $\alpha<1$.
Combining the three terms of \eqref{eq:split} proves \eqref{eq:slice}.
For the last term we apply the same bilinear estimate to differences
in one factor at a time. Since the first two terms also converge,
\eqref{eq:slice} holds for $B_y^N-B_y^M$ with a constant tending to
zero as $N,M\to\infty$.
\end{proof}

\begin{remark}[Time regularity]\label{rem:time-regularity}
In fact $\xi$, $E$ and $Q$ are smooth in time with values in
$\cC^{-\beta}(\T)$, $\cC^{\alpha-\beta}(\T)$ and $\cC^\alpha(\T)$,
respectively. As in the proof of \cref{lem:correction}, each time
derivative of a wave coefficient costs at most two powers of $\log n$.
The bounds remain summable, and time derivatives pass to the source
in the heat convolution. We do not need this extra regularity.
\end{remark}

\paragraph{Parabolic model bounds.}
Applying \cref{lem:slicing} to \cref{prop:bounds} gives, uniformly
in $z=(s,y),\lambda,\varphi,N$,
\begin{align}
 |\langle\xi^N,\varphi_z^\lambda\rangle|
   &\lesssim_\beta\lambda^{-\beta},\label{eq:first}\\
 |\langle (Q^N-Q^N(z))\xi^N-C^N,\varphi_z^\lambda\rangle|
   &\lesssim_\beta\lambda^{\alpha-\beta}.\label{eq:second}
\end{align}
Indeed, for \eqref{eq:second} we write
\[
 (Q^N-Q^N(z))\xi^N-C^N
 =B_y^N+\big(Q^N(\cdot,y)-Q^N(s,y)\big)\xi^N .
\]
Integrating \eqref{eq:slice} over the time slices controls the first
term. The second estimate of \cref{lem:slicing} controls the other.
Taking differences in each factor gives convergence in both bounds,
even for tests crossing $t=1$.

\begin{remark}\label{rem:threshold}
One has $\xi\notin\cC^{-1}_\s$ even locally near $(1,0)$, and thus
$\xi\notin L^\infty_t\cC_x^{-1}$ by \cref{lem:slicing}.
Indeed, take $n=2^j$ with
$R(t_n)=n$. On $|t-t_n|\le n^{-2}$ the change in $\log R$ is
$O(n^{-2}\log^2 n)$. For large $j$ this keeps $|\log_2 R-j|\le1/4$,
where $p_n=1$, all other weights vanish and $A\gtrsim n\log^2 n$.
Fix $x_0$ with $f(x_0)\ne0$ and use a single test
$\varphi(s,y)=c_0\chi(s,y)f(x_0+y)$, where $\chi$ is a nonnegative
smooth bump positive at zero and $c_0>0$ normalises the test.
Rescaling about $z_n=(t_n,x_0/n)$ gives
\[
 n^{-1}\langle\xi,\varphi_{z_n}^{1/n}\rangle
 \gtrsim \log^2 n\int\chi(s,y)f(x_0+y)^2\,\dd s\,\dd y\longrightarrow\infty ,
\]
which proves the claim.
\end{remark}

\section{The model and the solution}\label{sec:solution}
\label{sec:model_sol}

\subsection{The six symbols}\label{sec:model}

Fix $1<\beta<4/3$ and set $\alpha=2-\beta$. We take
$\beta<\gamma<2\alpha$, so the forcing regularity $\gamma-\beta$ is positive.
In gPAM each solution symbol is a polynomial times a product of
integrated forcing symbols. A forcing symbol is a solution symbol
multiplied by $\Xi$. Thus each integration together with its noise
contributes $\alpha$ to the degree. Two such pairs already have degree
$2\alpha>\gamma$, and a pair with a spatial coordinate has degree
$1+\alpha>2\alpha$. The time coordinate has degree two.
We denote by $\cA$ and $\cB$ the solution and forcing sectors respectively spanned by the following basis symbols.
\[
\renewcommand{\arraystretch}{1.15}
\begin{array}{c|ccc}
 \text{Solution sector }\cA & \one & \I\Xi & \X\\
 \text{Degree} & 0 & \alpha & 1\\ \hline
 \text{Forcing sector }\cB & \Xi & (\I\Xi)\Xi & \X\Xi\\
 \text{Degree} & -\beta & \alpha-\beta & 1-\beta
\end{array}
\]
Indeed $|\rho\Xi|<\gamma-\beta$ is equivalent to $|\rho|<\gamma$.
All three forcing degrees are negative. Of their integrals, only
$\I\Xi$ has degree below $\gamma$.

For $\xi\in C_c^\infty(\R\times\T)$ and $C$ smooth and bounded,
let $Q=K*\xi$. For $z=(s,y)$ and $w=(t,x)$ write $\delta x=x-y$
and $\delta H=H(w)-H(z)$ for the increment of any function $H$.
Define the model $Z(\xi,C)$ by
\begin{equation}\label{eq:model}
\begin{aligned}
 (\Pi_z\one)(w)&=1, &
 (\Pi_z\I\Xi)(w)&=\delta Q, &
 (\Pi_z\X)(w)&=\delta x,\\
 (\Pi_z\Xi)(w)&=\xi(w), &
 (\Pi_z((\I\Xi)\Xi))(w)&=\delta Q\,\xi(w)-C(w), &
 (\Pi_z(\X\Xi))(w)&=\delta x\,\xi(w).
\end{aligned}
\end{equation}
The re-expansion $\Gamma_{wz}$ fixes $\one$ and $\Xi$ and acts by
\[
 \Gamma_{wz}\I\Xi=\I\Xi+\delta Q\,\one,\qquad
 \Gamma_{wz}\X=\X+\delta x\,\one,\qquad
 \Gamma_{wz}(\rho\Xi)=(\Gamma_{wz}\rho)\Xi
 \quad(\rho\in\cA).
\]
The increments add, so the group law holds. Substitution gives
$\Pi_w\Gamma_{wz}=\Pi_z$, since the subtraction $C$ is independent
of the base point. As $0<\alpha<1$, the integration identity for
$\I\Xi$ subtracts just the value $Q(z)$. These are exactly the
admissibility identities needed at the stated cutoffs.

On these symbols the canonical lift and the action of the usual
one-parameter renormalisation subgroup are given by
\begin{equation}\label{eq:canonical}
 Z_{\mathrm{can}}(\xi):=Z(\xi,0),\qquad
 M_\kappa Z(\xi,C)=Z(\xi,C+\kappa),\qquad \kappa\in\R .
\end{equation}
Indeed, the renormalisation map sends $(\I\Xi)\Xi$ to $(\I\Xi)\Xi-\kappa\one$ before
applying $\Pi_z$, fixes the other symbols and leaves $\Gamma$
unchanged \cite[Section~3.5]{CFG17}.

\begin{proposition}\label{prop:model}
The smooth models $Z^N=(\Pi^N,\Gamma^N)$ defined by \eqref{eq:model}
from $(\xi^N,C^N)$ converge to an admissible model $Z=(\Pi,\Gamma)$
on $\R\times\T$ in the model topology on $\cA$ and $\cB$.
For every $S<1$, their restrictions to $\{t\le S\}$ agree with $Z$
for all sufficiently large $N$.
\end{proposition}

\begin{proof}
We check the model bounds and convergence on $J\times\T$ for an
arbitrary compact interval $J$, as in \cite[(2.17)]{Hairer2014}.
All models use the same kernel $K$ on the whole time axis.
The parabolic bounds \eqref{eq:first} and \eqref{eq:second} give
convergence for $\Xi$ and $(\I\Xi)\Xi$.
For $\X\Xi$, the centred coordinate supplies a factor $\lambda$
in \eqref{eq:first}, leaving a uniformly bounded family of rescaled
tests. For $\I\Xi$ we use convergence of $Q^N$ in $\cC^\alpha_\s$
on $D_J=(J+[-1,1])\times\T$, which contains the test supports.
This also gives convergence of the only varying re-expansion
coefficient, since
\[
 |(Q^N-Q^M)(w)-(Q^N-Q^M)(z)|
 \le \|Q^N-Q^M\|_{\cC^\alpha_\s(D_J)}\,d(w,z)^\alpha
\]
for $w,z\in D_J$. The polynomial symbols are fixed.

To identify the limit, write $Y=\lim_N(Q^N-W^N)$. Then
\[
 Q^N\xi^N-C^N=E^N+Y^N\xi^N
 \longrightarrow E+Y\xi\qquad\text{in }L^\infty_t\cC_x^{-\beta}.
\]
Indeed, multiplying $\phi(r)$ by $Y(t,y+\lambda r)$ costs at most
a constant times $\|Y(t,\cdot)\|_{C^2}$ in the spatial test norm.
By the proof of \cref{prop:bounds}, $Y^N\to Y$ uniformly in $C^2(\T)$.
Thus the centred product at any $z$ is $E+(Y-Q(z))\xi$,
independently of $J$. Both $\xi$ and the uncentred limit are spatially periodic
with time support in $I$, and $Q$ is bounded. All model distributions
are therefore tempered on the cover, since multiplication by a
polynomial preserves temperedness. The re-expansion identities and
spatial periodicity under simultaneous translation of the base point
and test pass to the limit.

The proof of \cref{prop:bounds} gives $Q=K*\xi$ on the whole cylinder,
so $\Pi_z\I\Xi=K*\xi-(K*\xi)(z)$ also across $t=1$.
Writing $\widetilde Q=\lim_N\widetilde Q^N$, we also obtain
\[
 L\widetilde Q=\xi,\qquad \xi=-\partial_x^2W,\qquad
 Q=\widetilde Q+(\partial_x^2\widehat K)*W .
\]
These identities pass to the limit in distributions. The common zero
past identifies $\widetilde Q$ as the causal periodic heat potential.

For any $S<1$, all terms with sufficiently large $n$ vanish throughout
$\{t\le S\}$ (\cref{fig:time-bands}). The truncated data therefore agree
there with the untruncated data for all large $N$. By causality the same is true
of $Q^N$ and hence of the models, for base points and tests in this
region.
\end{proof}

\Needspace{10\baselineskip}
\paragraph{Approximation by renormalised canonical models.}
We adapt the oscillatory construction of Chouk and Friz
\cite[Lemma~3.6 and Proposition~3.7]{CF} to a variable amplitude
and estimate the centred product at every test scale.

\begin{lemma}\label{lem:closure}
Let $\xi,C\in C_c^\infty(\R\times\T)$ and $\kappa>\sup C$.
With $Z_{\mathrm{can}}$ and $M_\kappa$ as in \eqref{eq:canonical},
there exist $\zeta_n\in C_c^\infty(\R\times\T)$ such that
\[
 M_\kappa Z_{\mathrm{can}}(\zeta_n)\longrightarrow Z(\xi,C)
\]
in the model topology on $\cA$ and $\cB$ for every $1<\beta<4/3$.
\end{lemma}

\begin{proof}
Choose $\chi\in C_c^\infty(\R)$ equal to one on $[-1,1]$. Set
\[
 a_n(t,x)=\chi(t/n)\sqrt{2(\kappa-C(t,x))},\qquad
 v_n=\frac{a_n}{n}\cos(nx),\qquad
 b_n=Lv_n,\qquad \zeta_n=\xi+b_n .
\]
All derivatives of $a_n$ are bounded uniformly in $n$. On any fixed
strip $[-M,M]\times\T$, including a unit margin, we have
$a_n^2/2=\kappa-C$ as soon as $n\ge M+1$.

First consider a spatial test at time $t$. Since
\[
 b_n=n a_n\cos(nx)+2(\partial_x a_n)\sin(nx)
       +n^{-1}(La_n)\cos(nx),
\]
estimating directly or integrating by parts twice in space gives
\begin{equation}\label{eq:osc-test}
 |\langle b_n(t,\cdot),\phi_y^\lambda\rangle|
 \lesssim n(1+n\lambda)^{-2}
 \lesssim n^{1-\beta}\lambda^{-\beta}.
\end{equation}
This estimate is uniform over the whole time axis.

Since $v_n$ vanishes in the remote past, $P*b_n=v_n$.
Transferring $L$ to the smooth remainder gives
\[
 q_n:=K*b_n=v_n-s_n,\qquad s_n=(L\widehat K)*v_n .
\]
To bound $s_n$ and its first two derivatives, differentiate the
kernel and integrate by parts once in space using
$\cos(nx)=n^{-1}\partial_x\sin(nx)$. All derivatives of
$\widehat K$ and $a_n$ are uniformly bounded. The source time
interval has length $O(n)$, so $\|s_n\|_{C^2}\lesssim n\,n^{-2}=n^{-1}$.
Since
$|\delta v_n|\lesssim\min\{n^{-1},d(w,z)\}$ for $d(w,z)\le1$,
\[
 \|q_n\|_{\cC^\alpha_\s}\lesssim n^{\alpha-1}=n^{1-\beta}.
\]
This controls $\I\Xi$ and all differences of re-expansions.

It remains to check $(\I\Xi)\Xi$. For $|t|\le M+1$ and $n\ge M+1$,
\[
 v_n b_n-\kappa=-C+(\kappa-C)\cos(2nx)+O(n^{-1}).
\]
As $n\to\infty$ the oscillatory term tends to zero against each fixed
smooth test, leaving the variable subtraction $-C$ (\cref{fig:oscillatory-limit}).
For convergence in the model topology we must also control tests
whose scale shrinks with $n$.

\begin{figure}[!ht]
 \centering
 \oscillatoryLimit
 \caption{The leading term $-C+(\kappa-C)\cos(2nx)$ and its
 distributional limit $-C$ (thick curve) on a time slice with
 $C=1+\tfrac12\cos x$ and $\kappa=2$. The period of the cosine
 shrinks from $\pi/3$ to $\pi/12$ while the amplitude $\kappa-C$ stays fixed.}
 \label{fig:oscillatory-limit}
\end{figure}

Take $z=(t,y)$ and $w=(t,x)$ at the same time. The difference of
the two realisations at $z$ is
\begin{align*}
 &(\delta Q+\delta q_n)(\xi+b_n)-\kappa
       -\big(\delta Q\,\xi-C\big)\\
 &\qquad=\delta(Q-s_n)\,b_n-v_n(z)b_n+(\kappa-C)\cos(2nx)+O(n^{-1}),
\end{align*}
where the uniform error includes $\delta q_n\,\xi$. As in
\cref{prop:bounds}, multiplication by the smooth increment
$\delta(Q-s_n)$ gains a factor $\lambda$ in \eqref{eq:osc-test}.
The other two displayed terms give $O((1+n\lambda)^{-2})$ after
testing, since $|v_n(z)|\lesssim n^{-1}$. Thus the spatial pairing
is bounded by a constant times
\[
 \frac{n\lambda+1}{(1+n\lambda)^2}+n^{-1}
 \lesssim (n\lambda)^{\alpha-\beta},
\]
since $0<\beta-\alpha<1$. Passing to parabolic tests by
\cref{lem:slicing} gives convergence of both
columns, with error $O(n^{1-\beta})$ in the model bounds. The
factor $\delta x$ gains $\lambda$ for $\X\Xi$. The same sequence
works on every strip and for every stated grading.
\end{proof}

\subsection{The lifted equation}\label{sec:lift}

Fix $D=[t_0,S]\times\T$ and $0<\eta<\alpha$. Write
$\cD^{\gamma,\eta}(D;V)$ for the space of modelled distributions
over $Z$ in the sector $V$, with bounds on $D$ weighted at
$\{t=t_0\}$ as in \cite[Definition~6.2]{Hairer2014}.
We omit $V$ for the solution sector $\cA$. A solution has the form
\[
 U=u\one+h\I\Xi+a\X\in\cD^{\gamma,\eta}(D),
\]
where $u,h,a\colon(t_0,S]\times\T\to\R^2$. Only $u$ has a prescribed
trace at $t_0$, where it must extend continuously to $u_0$.
On $[t_0,T)\times\T$ we require these conditions and the equation
below on every $[t_0,S]\times\T$ with $t_0<S<T$.

For $z=(s,y)$ and $w=(t,x)$ in $D$ with $s,t>t_0$, put
$\rho_z=1\wedge\sqrt{s-t_0}$, $\rho=\rho_z\wedge\rho_w$ and
$d=d(w,z)$. In these coordinates the bounds defining
$\cD^{\gamma,\eta}(D)$ are
\begin{equation}\label{eq:size}
 |u(z)|\lesssim 1,\qquad
 |h(z)|\lesssim\rho_z^{\eta-\alpha},\qquad
 |a(z)|\lesssim\rho_z^{\eta-1}
\end{equation}
and, for $0<d\le\rho$,
\begin{equation}\label{eq:increments}
\begin{aligned}
 |u(w)-u(z)-h(z)\delta Q-a(z)\delta x|
    &\lesssim d^\gamma\rho^{\eta-\gamma},\\
 |h(w)-h(z)|&\lesssim d^{\gamma-\alpha}\rho^{\eta-\gamma},\\
 |a(w)-a(z)|&\lesssim d^{\gamma-1}\rho^{\eta-\gamma}.
\end{aligned}
\end{equation}
The constants may depend on $D$. Since $|\delta Q|\lesssim d^\alpha$,
these bounds give
$|u(w)-u(z)|\lesssim d^\alpha\rho^{\eta-\alpha}$.
In particular $u$ is locally $\alpha$-H\"older in the interior.
The first line of \eqref{eq:increments} gives $\Rec U=u$
\cite[Proposition~3.28]{Hairer2014}.

Since $\gamma<2\alpha$, the Taylor expansion of $g$ stops at first
order. Multiplication by $\Xi$ then gives the map
\begin{equation}\label{eq:forcing}
 \begin{aligned}
 \cF\colon\cD^{\gamma,\eta}(D)&\longrightarrow
    \cD^{\gamma-\beta,\eta-\beta}(D;\cB),\\
 U&\longmapsto g(u)\Xi+Dg(u)h\,(\I\Xi)\Xi+Dg(u)a\,\X\Xi .
 \end{aligned}
\end{equation}
The three coefficients in the forcing
space satisfy exactly \eqref{eq:size} and \eqref{eq:increments},
since the degrees, regularity and weight all decrease by $\beta$.
The size bounds follow from boundedness of $g$ and $Dg$.
For the first coefficient of \eqref{eq:forcing} the re-expansion
cancels the linear terms in $\delta Q$ and $\delta x$. The Taylor
error is bounded by
\[
 d^{2\alpha}\rho^{2\eta-2\alpha}
 \le d^\gamma\rho^{\eta-\gamma}.
\]
For the other coefficients, the increment of $Dg(u)$ times a
coefficient of degree $b=\alpha$ or $1$ costs at most a constant
times $d^\alpha\rho^{2\eta-\alpha-b}
\le d^{\gamma-b}\rho^{\eta-\gamma}$, as required.

\paragraph{The projected equation on a smooth interval.}
Suppose that $Z$ is smooth on $D$. For any
$V=v_0\Xi+v_1(\I\Xi)\Xi+v_2\X\Xi\in\cD^{\gamma-\beta,\eta-\beta}(D;\cB)$,
reconstruction at positive elapsed times is given by
\begin{equation}\label{eq:diagonal}
 (\Rec V)(z)=\xi(z)v_0(z)-C(z)v_1(z).
\end{equation}
Indeed subtracting $(\Pi_zV(z))(w)$ from the right-hand side at $w$
gives
\[
 \xi(w)\big[v_0(w)-v_0(z)-v_1(z)\delta Q-v_2(z)\delta x\big]
       -C(w)\big[v_1(w)-v_1(z)\big].
\]
On each compact subinterval away from $t_0$ this is
$O(d^\gamma+d^{\gamma-\alpha})=O(d^{\gamma-\beta})$.
This pointwise reconstruction bound determines the value uniquely by
setting $w=z$. It also implies the usual test-function estimate
\cite[Remark~3.15]{Hairer2014}. The smooth representatives $\xi$ and
$-C$ are themselves determined by the model, by evaluating its first
two forcing columns on the diagonal.

Let $P_t$ be the heat semigroup on the circle. Set
\begin{equation}\label{eq:mild}
 H(t)=P_{t-t_0}u_0+
      \int_{t_0}^t P_{t-s}\big(\Rec\cF(U)\big)(s)\,\dd s .
\end{equation}
The time integral implements extension by zero before $t_0$.
The projected fixed point for $U\in\cD^{\gamma,\eta}(D)$ is
\begin{equation}\label{eq:coordinates}
 u=H,\qquad h=g(u),\qquad a=\partial_x H-g(u)\partial_x Q .
\end{equation}
The last two identities are imposed at positive elapsed times.
For a fixed point, \eqref{eq:forcing} and \eqref{eq:diagonal} give
$\Rec\cF(U)=g(u)\xi-C\,Dg(u)g(u)$, which is bounded up to $t_0$
on every such compact interval.

To see the projection in the usual lifted heat equation
\cite[(5.15)--(5.16) and Section~7]{Hairer2014}, one can adjoin the
polynomial sector and extend integration to $\cB$
\cite[Theorem~5.14]{Hairer2014}. Only $\I\Xi$ survives below $\gamma$,
with coefficient $g(u)$. The extra integrals have degrees $2\alpha$
and $1+\alpha$, both strictly between $\gamma$ and two. Their Taylor
subtractions give zero value and zero spatial derivative at the base
point. Thus the polynomial part through degree one is the Taylor
polynomial at $z$ of
\[
 w\longmapsto H(w)-g(u(z))\big(Q(w)-Q(z)\big).
\]
This gives precisely \eqref{eq:coordinates}, with the full heat
kernel in $H$. In particular any continuation must satisfy these
identities on every earlier smooth interval.

\begin{lemma}\label{lem:lift}
Suppose $Z$ is smooth on $D=[t_0,S]\times\T$ and $u$ is a smooth
solution of \eqref{eq:smooth} on $D$ with initial value $u_0$.
Then the fixed point \eqref{eq:coordinates} has a unique solution
in $\cD^{\gamma,\eta}(D)$, given by
\begin{equation}\label{eq:lift}
 U=u\one+g(u)\I\Xi+
       \big(\partial_xu-g(u)\partial_xQ\big)\X .
\end{equation}
\end{lemma}

\begin{proof}
By \eqref{eq:mild} and \eqref{eq:coordinates}, the leading coefficient
of any fixed point solves the mild equation for \eqref{eq:smooth}.
Conversely, every smooth solution of \eqref{eq:smooth} satisfies
that mild equation by integrating
$\partial_s(P_{t-s}u(s))=P_{t-s}Lu(s)$ from $t_0$ to $t$.
There is at most one continuous mild solution. Indeed the reaction
in \eqref{eq:smooth} is uniformly Lipschitz on the compact time
interval, since $g$ has bounded derivatives and $\xi,C$ are smooth.
The heat semigroup is a contraction in the supremum norm, so
Gronwall's inequality gives uniqueness.

It remains to check that the lift \eqref{eq:lift} belongs to
$\cD^{\gamma,\eta}(D)$. Smoothness gives \eqref{eq:size}.
The first left-hand side of \eqref{eq:increments}
is $O(d^2)$ by Taylor expansion of $u$ and $Q$ and the choice of
$a$. The other two are $O(d)$ by smoothness. Since $\gamma<2$ and
$\gamma-\alpha,\gamma-1<1$, these estimates imply
\eqref{eq:increments} uniformly up to $t_0$, as $\rho^{\eta-\gamma}\ge1$.
The lift satisfies \eqref{eq:coordinates}, which also determines it
uniquely.
\end{proof}

\subsection{Proof of the counterexample}

\begin{proof}[Proof of \cref{thm:main}]
Choose $t_0\in(0,1)$ so late that $R(t)\ge 2R_0$ for $t_0\le t<1$, with
$R_0>4$ as in \cref{sec:construction}. Take $u_0=u(t_0,\cdot)$ and
put $T_*=1-t_0$. Translate the data and the models by the same time
shift $t\mapsto t+t_0$ on the whole real line, including negative
times. The translated radius is $r(t)=R(t_0+t)=\exp(1/(T_*-t))$.
Convolution with $K$ commutes with this translation. The
model bounds on $J\times\T$ after the shift are those on
$(J+t_0)\times\T$ before it. Thus \cref{prop:model} gives convergence
to $Z$ on $\R\times\T$ for every allowed $\beta,\gamma$.
The translated driver is a locally finite sum of smooth waves for
$t<T_*$ and vanishes for $t\ge T_*$. Taking $\beta$ arbitrarily
close to one in \cref{prop:bounds} and using \cref{lem:slicing} gives the
claimed spatial and parabolic regularities for every $\ve>0$.
The endpoint failure follows from \cref{rem:threshold}.

For the canonical approximations take the strips $[-M,M]\times\T$
and gradings $\beta_M=1+1/(4(M+1))$, $M\ge1$. First approximate $Z$
by a translated truncation $Z^{N(M)}$ with $N(M)\ge M$ using
\cref{prop:model}. Choose $\kappa_M>\max\{M,\sup C^{N(M)}\}$ and apply
\cref{lem:closure} to approximate this truncation by
$M_{\kappa_M} Z_{\mathrm{can}}(\zeta_M)$. In each step take the forcing
and potential errors below $\ve_M=1/(2(M+1))$ at grading $\beta_M$ on the
strip, including a unit margin for the potential. The triangle inequality
gives an error at most $2\ve_M$ (\cref{fig:diagonal}). For each fixed
$\beta>1$ we eventually have $\beta_M\le\beta$. The test bounds then
only weaken, as do the increment bounds for $d\le1$. For $d>1$ the
supremum bound controls the increment error by $4\ve_M$. This proves
convergence for a single sequence at all the stated gradings.

\begin{figure}[!ht]
 \centering
 \modelApproximations
 \caption{The two errors are measured on the $M$th strip at grading
 $\beta_M$. The renormalised canonical lifts converge to $Z$.
 For each fixed $0<S<T_*$, the truncations $Z^{N(M)}$ agree with $Z$
 on $[0,S]\times\T$ for all sufficiently large $M$.}
 \label{fig:diagonal}
\end{figure}

To identify the solution we use the smooth truncations.
Fix $0<\eta<2-\beta$ and write $D_S=[0,S]\times\T$.
For each $0<S<T_*$, \cref{prop:model} gives $Z^N=Z$ on $D_S$ for all
sufficiently large $N$. The translated profile \eqref{eq:v} solves
\eqref{eq:smooth} there by \eqref{eq:conclusion}, since $C\,g(u)=0$.
By \cref{lem:lift} it has a unique lift in $\cD^{\gamma,\eta}(D_S)$.
These lifts agree on overlaps by \eqref{eq:lift}, giving a unique
$U\in\cD^{\gamma,\eta}([0,T_*)\times\T)$. Its reconstruction is the
same profile for every $\beta,\gamma,\eta$, with the uniform error
bound of \cref{lem:correction}.

A continuation past $T_*$ would in particular belong to
$\cD^{\gamma,\eta}(D_{T_*})$ and agree with this solution on every
$D_S$ with $S<T_*$. By \eqref{eq:size} its coefficient of $\one$
would be bounded up to $T_*$. This contradicts \cref{lem:correction},
which gives
\[
 \inf_{x\in\T}|u(t,x)|\ge r(t)-O(1)
 \longrightarrow\infty\qquad(t\uparrow T_*). \qedhere
\]
\end{proof}

\begin{remark}[The full singular range]\label{rem:full-range}
The restriction $\beta<4/3$ keeps the fixed point within the six
symbols of \cref{sec:model}. We sketch how to use the same data for
any $1<\beta<2$. The embedding
$\cC^{-p}_\s\subset\cC^{-\beta}_\s$ for $p<\beta$ gives the noise
bound immediately. The model requires a further step. For instance,
$\I((\I\Xi)\Xi)\Xi$ has degree $4-3\beta$ and enters the forcing
sector as soon as $\beta\ge4/3$.

Choose $\beta<\gamma<2$ and an irrational
$1<p<\min(\beta,4/3)$. First give $\Xi$ degree $-p$. Take the
symbols needed at the target cutoffs and close this list under
factors and lower terms in both re-expansions. The list is finite
since each strict reduction removes an integration or lowers the
polynomial degree. Choose the moment cancellations of $K$ through
the largest degree needed in this auxiliary grading. The estimates
of \cref{sec:bounds} still apply.

At degree $-p$ the only negative forcing symbols are the three
already constructed. Every other forcing symbol $\tau$ has strictly
positive degree. Its realisation is determined by reconstruction
from the lower terms \cite[Propositions~3.31 and~4.11]{Hairer2014}.
On smooth models this amounts to prescribing
\[
  (\Pi_z\tau)(w)
   =\big(\Pi_w(\Gamma_{wz}\tau-\tau)\big)(w)
\]
for each such $\tau$. Use ordinary products in the solution sector
and extend by integration with Taylor subtraction
\cite[Theorem~5.14]{Hairer2014}. The irrational grading avoids integer
integration degrees. These steps propagate convergence from the
three negative symbols.

Now assign $\Xi$ degree $-\beta$. At $\I\sigma$ restore the terms
of the old Taylor subtraction whose polynomial degrees are at least
$D=|\sigma|_\beta+2$. For example, at $\beta=3/2$ the spatial
linear term must be restored in $\I((\I\Xi)\Xi)$, whose new degree
is one. Working from the leaves upwards gives a multiplicative
change of basis $M_z$ fixing polynomials and $\Xi$. Set
\[
 \Pi_z^\beta=\Pi_z^p M_z,\qquad
 \Gamma_{wz}^\beta=M_w^{-1}\Gamma_{wz}^p M_z .
\]
The inverse exists by triangularity in the number of integrations.
The restored coefficients converge by the Taylor estimates at the
auxiliary grading. Each term of $M_z\tau$ has $p$-degree at least
$|\tau|_\beta$, giving the required model bound.
For re-expansions compare polynomial
coefficients in $M_w\Gamma_{wz}^\beta=\Gamma_{wz}^p M_z$ inductively.
A lower integrated term of degree $D'$ contributes to a restored
monomial of degree $k$ only if $D'\le k$. Its factor $d^{D-D'}$
therefore suffices for the bound $d^{D-k}$, even at equality.
The same estimates apply to differences of approximations.
At the target grading we allow nonpolynomial symbols of integer
degree as in \cite[Definition~5.1]{BHZ2019}.

All restored monomials have positive degree and $M_z$ fixes $\I\Xi$.
Thus the only potentially nonzero forcing values on the diagonal
remain $\xi$ and $-C$. On smooth intervals the additional integrated
coefficients of the lift are determined in increasing order of degree,
starting with $g(u)$ for $\I\Xi$. The reconstructed equation is still
\eqref{eq:smooth}, with the same exploding trajectory.
\end{remark}

\end{document}